\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{needspace}
\usepackage{amsmath,amssymb,amsthm,txfonts,microtype,indentfirst}
\renewcommand{\labelenumi}{(\roman{enumi})}

\usepackage[paper=a4paper,textwidth=15cm,textheight=23.5cm,centering]{geometry}
\usepackage[hyperfootnotes=false,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,linktoc=all]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\eps}{\varepsilon}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\one}{\mathbf 1}

\newcommand{\gam}{\gamma}
\newcommand{\kk}{\kappa}

\newcommand{\loss}{\mathcal L}
\newcommand{\meas}{\mathcal M}
\newcommand{\dom}{\mathcal D}
\newcommand{\vlay}{V_Y}
\hypersetup{pdftitle={The tenth moment in the first spacing problem and local moments on boxes},pdfauthor={Ziming Wang}}
\title{The tenth moment in the first spacing problem\\and local moments on boxes}
\makeatletter
\renewcommand{\@maketitle}{%
\begin{center}
\begin{minipage}{14cm}\centering
{\Large\bfseries\@title\par}
\end{minipage}\par
\medskip
{\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
\end{center}}
\makeatother
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\markboth{\normalfont\footnotesize\scshape Ziming Wang}
{\normalfont\footnotesize\scshape The first spacing problem and local moments}
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{2020 \textit{Mathematics Subject Classification}. Primary 11L07.
Secondary 42B10.\newline
\textit{Key words and phrases.} First spacing problem, exponential sums, decoupling, mean values.}
\endgroup

\begin{abstract}
For $0<\delta\le N^{-1}$ we show that the tenth moment in the first spacing
problem has order $N^5+N^{31/4}\delta^{7/4}$ up to a factor $N^\varepsilon$.
This gives the bound $O_\varepsilon(N^{5+\varepsilon})$ at $\delta=N^{-11/7}$,
the threshold indicated by Bourgain's lower bound \cite[Section~4]{Bmean}.
We obtain matching orders for the associated integer counts with two independent
tolerances. More generally, we determine the moments of orders $6\le p\le12$
on boxes with two independently varying widths for sums along
$(t,t^2,\phi(t),\psi(t))$. Under quantitative $C^4$ bounds with $\phi^{(3)}$
and $(\psi^{(3)}/\phi^{(3)})'$ bounded away from zero, the sign of $\psi^{(3)}/\phi^{(3)}$
governs the difference between positive and symmetric boxes below the eleventh moment.

\end{abstract}
\begingroup
\small
\setlength{\baselineskip}{10pt}
\let\spacingaddvspace\addvspace
\renewcommand{\addvspace}[1]{\spacingaddvspace{3pt plus 1pt}}
\tableofcontents
\endgroup

\section{Introduction}

\subsection{Background and motivation}

Let $N\ge2$ be an integer, $e(t)=\exp(2\pi\mathrm i t)$ and
$t_n=n/N$. We use $I_*=[N/2,N]$ or $I_*=[N,2N]$, and write
$\dom=N^{-1}I_*$. For $\delta,\Delta>0$ define
\begin{equation}\label{eq:spacing}
N_p(\delta,\Delta)=\int_{[0,1]^4}
\left|\sum_{n\in I_*\cap\Z}
e\left(nx_0+n^2x_1+\frac{t_n^{3/2}}{\delta}x_2+
\frac{t_n^{1/2}}{\Delta}x_3\right)\right|^p\,dx.
\end{equation}
The tenth moment with $\Delta=N\delta$ is the first spacing problem considered by
Bourgain \cite[Sections~0 and~4]{Bmean} in the Bombieri--Iwaniec method.
In the expansion of the tenth power, orthogonality in $x_0,x_1$ imposes two
equalities on the two ordered quintuples, one for the sums of their entries and
one for the sums of their squares. The remaining conditions allow errors
$\delta N^{3/2}$ and $\Delta N^{1/2}$ in the sums of the $3/2$ and $1/2$
powers, respectively. Taking the same quintuple on both sides already gives
order $N^5$ solutions. How large can the tolerances be while the count remains
$O_\eps(N^{5+\eps})$ for every $\eps>0$? In Section~\ref{sec:spacing} we compare
the count with a symmetric integral by two nonnegative Fourier weights.

Bourgain \cite[Section~4, Theorem~4 in the preprint]{Bmean} obtained the upper bound
$$
N_{10}(\delta,\Delta)\lesssim_\eps
N^\eps\left(N^5+(\delta+\Delta)N^6+\delta\Delta^{3/4}N^7\right)
$$
for $0<\delta<\Delta\le1$. He also gave a lower bound explaining the
last term. For $\Delta=N\delta$ he proved $N_{10}\lesssim_\eps N^{5+\eps}$
in the range $N^{-2}\le\delta\le N^{-33/18}$ and identified
the obstruction at $\delta=N^{-11/7}$ immediately after Theorem~9
of the preprint. At this last value $\delta\Delta^{3/4}N^7=N^5$, whereas
$\Delta N^6=N^{38/7}$. Thus the estimate with independent tolerances
does not by itself give the expected bound at the threshold.
We show for the powers in \eqref{eq:spacing} that the term
$(\delta+\Delta)N^6$ can be omitted throughout the two-parameter range.
This yields the threshold $11/7$, including the endpoint. The
Robert--Sargos moments with phase $n^2x+\lambda n^4y$ discussed in
\cite[Section 5]{Bmean} are a separate problem and are outside our results.

To see which features of the powers in \eqref{eq:spacing} matter, take
$\gam(t)=(t,t^2,\phi(t),\psi(t))$ on $\dom$. For intervals $I\subset I_*$
write
$$
S_I(X)=\sum_{n\in I\cap\Z}e(X\cdot\gam(t_n)),\quad X=(X_1,X_2,u,v).
$$
We integrate over $\Omega=[0,N]\times[0,N^2]\times\mathcal R$, where
$\mathcal R$ is $[0,U]\times[0,V]$ or $[-U,U]\times[-V,V]$, and set
$$
\meas_p(I,\Omega)=\int_\Omega |S_I(X)|^p\,dX.
$$
The first two intervals are full periods. Orthogonality in $X_1$
gives a mean square comparable to $N$ for $I=I_*$. Consequently
$\meas_p(I_*,\Omega)\gtrsim N^{3+p/2}UV$ for $p\ge2$.
A fixed small neighborhood of the origin gives a second lower bound
of order $N^p$ when $U,V\ge1$. Even when these quantities agree,
additional contributions may come from short intervals on the curve.

For comparison, consider $I_*=[N/2,N]$, $U=N^a$, $V=N^b$ with
$a\ge b\ge0$ and $a+b=p/2-3$. In this case the square-root cancellation
estimate for the full sum is
\begin{equation}\label{eq:goal}
\meas_p(I_*,\Omega)\lesssim_\eps N^{p+\eps}.
\end{equation}
Demeter \cite[Conjecture~8.1 in the preprint]{Dem} asked for \eqref{eq:goal}
on positive boxes for $11\le p\le12$ with real analytic phases on $(0,3)$.
Besides bounds on the first four derivatives and a positive lower bound
on $|\phi'''|$, he imposed a two-parameter determinant condition implying
$$
\left|\phi'''(t)\psi^{(4)}(s)-\phi^{(4)}(t)\psi'''(s)\right|
\ge c>0\quad (s,t\in[1/2,1]).
$$
His transversality arguments compare derivatives at different parameters.
We will need the determinant bound only for $s=t$. Indeed, the
monotonicity it implies for the ratio of the third derivatives yields
the separated Jacobian estimates by Rolle's theorem.

Bourgain \cite{Bou} obtained a twelfth moment estimate with $a=2$ in
work on the zeta function. Demeter \cite[Theorem~1.2]{Dem} treated the
general curves of his conjecture at $p=12$ for $3/2\le a\le2$.
For $b=0$ and $11\le p\le12$, \eqref{eq:goal} follows from Demeter,
Guth and Wang \cite[Theorem~3.3 and Remark~3.4 in the preprint]{DGW}. One fixes $v$,
absorbs its phase in the coefficients and takes $\beta=3-a$ there.
Then $12-2\beta=p$. A constant extension of $\phi'''$ followed by
integration gives a $C^3$ phase down to zero, and coefficients of modulus at
most one are averages of unimodular coefficients.

For the quartic moment curve, Glidewell \cite[Corollary 1.4]{Gli} proved
bounds with coefficients in a range including $11\le p\le12$, $a\ge2$,
$0<b\le1$. His Theorem~1.3 also gives a broad estimate below eleven.
Fang, Fang, Guo and He \cite[Theorems 1.1 and 1.2]{FFGH} proved the full
positive-box estimate for this curve for $11\le p\le12$ and for $p=10$.
For $10<p<11$, their Proposition~4.2 gives the estimate when $b\ge a/4$,
or equivalently $a\le2(p-6)/5$. Their use of quadratic rational arcs
and short sums on intervals of controlled curvature is essential to our proof.
On symmetric boxes Demeter \cite[Theorem~8.2 in the preprint]{Dem} exhibited an obstruction
for $p<11$ and $b>0$. We compute the size of this obstruction for the
whole class of curves below.

In earlier work \cite[Theorem~1.1]{Wang} we proved the critical-volume estimate
\eqref{eq:goal} for the general phases of \eqref{eq:class} below, for
$11\le p\le12$ on symmetric boxes and for all subintervals of $[N/2,N]$.
That result also permits coefficients of modulus at most one and translates
in the last two coordinates when $a\ge2$ or $p=12$. The present argument uses
the normalization, pruning and curvature decomposition of \cite{Wang}.
We give the details, since below eleven the small fourth width and the actual
amplitude on the set being integrated enter the estimates separately.

\subsection{Main results}

For \eqref{eq:spacing} we allow either ordering of the two tolerances.
Let $N_8(\delta)$ denote the three-variable eighth moment obtained by
omitting the term in $x_3$ and its integration. Thus $N_8(\delta)$
and $N_8(\delta,\Delta)$ refer to different sums.

\begin{theorem}\label{th:spacing}
For $\delta,\Delta>0$ let $r=\min(1,\delta,\Delta)$ and
$s=\min(1,\max(\delta,\Delta))$. Define
$$
B_8=N^4+N^5rs^{1/4},\quad
B_{10}=N^5+N^7rs^{3/4},\quad
B_{12}=N^6+N^9rs.
$$
For $p=8,10,12$ and every $\eps>0$,
\begin{equation}\label{eq:spacemain}
B_p\lesssim N_p(\delta,\Delta)\lesssim_\eps N^\eps B_p .
\end{equation}
The same bounds hold for the number of ordered $p$-tuples specified
in \eqref{eq:tuple} below. For $0<\delta\le1$,
\begin{equation}\label{eq:eighth}
N^4+N^5\delta\lesssim N_8(\delta)\lesssim_\eps
N^\eps(N^4+N^5\delta).
\end{equation}
\end{theorem}

In particular, for $0<\delta\le N^{-1}$ the quantities $B_{10}$ and
$B_{12}$ at $\Delta=N\delta$ are
\begin{equation}\label{eq:special}
N^5+N^{31/4}\delta^{7/4},\quad N^6+N^{10}\delta^2.
\end{equation}
For $N^{-1}<\delta\le1$ they become $N^5+N^7\delta$ and $N^6+N^9\delta$.
The two terms in $B_{10}$ agree at $\delta=N^{-11/7}$. For each fixed
$0<\eta\le4/7$, the choice $\delta=N^{-11/7+\eta}$ gives a lower bound
of order $N^{5+7\eta/4}$. Thus the obstruction concerns a fixed positive change of the exponent.
Multiplying $N^{-11/7}$ by a fixed power of $\log N$ is still consistent
with the $N^{5+\eps}$ bound for every $\eps>0$.
The upper bound in \eqref{eq:eighth} is due
to Bombieri and Iwaniec, as recorded by Bourgain \cite[Section 0]{Bmean}.

We prove Theorem~\ref{th:spacing} by allowing the two widths to vary
independently in the more general sum $S_I$. Throughout the proof let
\begin{equation}\label{eq:params}
6\le p\le12,\quad \kk=p/2-3,\quad U\ge V\ge1.
\end{equation}
We assume that the phases are real-valued and, for a fixed $C>0$,
\begin{equation}\label{eq:class}
\phi,\psi\in C^4,\quad
\max_{1\le j\le4}\left(\|\phi^{(j)}\|_\infty+
\|\psi^{(j)}\|_\infty\right)\le C,\quad
|\phi'''|\ge C^{-1},\quad |\rho'|\ge C^{-1},\quad
\rho=\psi'''/\phi''' .
\end{equation}
On the diagonal the determinant above is $(\phi^{(3)})^2\rho'$.
Thus Demeter's hypotheses imply \eqref{eq:class}, with a change of the constant.
The assumptions in \eqref{eq:class} are strictly weaker even among analytic phases.
For instance,
take $\phi'''(t)=\exp(2t^2)$ and $\psi'''(t)=t\exp(2t^2)$.
Then $\rho'=1$, whereas the two-parameter determinant equals
$\exp(2t^2+2s^2)(1+4s(s-t))$ and vanishes at $t=1,s=1/2$.

\begin{theorem}\label{th:main}
Assume \eqref{eq:params} and \eqref{eq:class}. Define $\loss$ by the
following table. Use the first row on symmetric boxes and also on
positive boxes if $\rho$ is negative somewhere on $\dom$.
Use the second row on positive boxes when $\rho\ge0$ on $\dom$.
\begin{equation}\label{eq:table}
\setlength{\arraycolsep}{4pt}
\renewcommand{\arraystretch}{1.4}
\begin{array}{c|c|c|c|c}
&6\le p\le7&7\le p\le10&10\le p\le11&11\le p\le12\\ \hline
\text{Symmetric or }\min\rho<0 & VU^{(7-p)/3} & V^{(11-p)/4} & V^{(11-p)/4} & 1\\
\text{Positive, }\rho\ge0 & VU^{(7-p)/3} & V^{(10-p)/3} & 1 & 1
\end{array}
\end{equation}
For every integer $N\ge2$, every interval $I\subset I_*$ and every $\eps>0$,
\begin{equation}\label{eq:main}
\begin{aligned}
\meas_p(I,\Omega)&\lesssim_{C,\eps} N^\eps
\left(N^{3+p/2}UV+N^p\loss\right),\\
\meas_p(I_*,\Omega)&\gtrsim N^{3+p/2}UV+N^p\loss .
\end{aligned}
\end{equation}
The lower bound depends only on $C$, except that in the first row
on positive boxes it may also depend on the length of a subinterval
where $\rho\le-c<0$ and on $c$.
If $U\ge N^2$, the upper bound with the first row holds with arbitrary
coefficients of modulus at most one and arbitrary translates of $\mathcal R$.
\end{theorem}

The shared endpoints in \eqref{eq:table} give the same value from either
column. The second row includes the case of a zero of $\rho$ at an endpoint.
On the surface $UV=N^\kk$, both rows give \eqref{eq:goal} for
$11\le p\le12$. Taking $I_*=[N/2,N]$ and changing variables by
$X_1=Nx_0$, $X_2=N^2x_1$ gives the bound $N^{p-3+\eps}$ in
Demeter's conjecture \cite[Section~8]{Dem}.

We spell out the part of the unweighted estimate that already follows
from \cite[Theorem~1.1]{Wang} on $I_*=[N/2,N]$. Suppose $11\le p\le12$.
If $UV\le N^\kk$, enlarge $U$ to $N^\kk/V$ and use positivity of
the integrand. If $N^\kk\le UV\le N^3$, set
$$
p_0=6+2\log_N(UV),\quad p\le p_0\le12 .
$$
The box has critical volume for $p_0$. Applying the earlier result at
$p_0$ and taking the normalized $L^p$ mean by H\"older gives the volume
term in \eqref{eq:main}, up to $N^\eps$. For $UV>N^3$, take
$V_0=\min(V,N^{3/2})$ and $U_0=N^3/V_0$. Then
$V_0\le U_0\le U$. Cover the last two intervals by
$O(UV/N^3)$ translates of the corresponding rectangle. The translated
twelfth moment estimate and H\"older give the same conclusion.
The other interval $[N,2N]$ follows by taking $M=2N$ and using the
phases $\phi(2t),\psi(2t)$ on $[1/2,1]$. Replacing the first two
variables by $2X_1,4X_2$ takes the periods to $M,M^2$ with Jacobian
$8$. This changes the bounds only by constant factors.
For the tenth moment at the spacing threshold, the intermediate
exponent given by this argument would be $6+2(15/7)=72/7<11$.

The phase class is invariant under
independent sign changes of $\phi,\psi$. This explains why a uniform
positive-box result for the whole class gives the symmetric-box
estimate in this range. For a fixed pair of phases the distinction
is necessary below eleven. For instance $\phi=t^3$, $\psi=t^4$
give $\rho=4t>0$, whereas changing $\psi$ to $-t^4$ places the
positive box in the first row.
The independent widths are needed already at the tenth moment in
\eqref{eq:special}. At its threshold we have $U=N^{11/7}$ and $V=N^{4/7}$,
so $UV=N^{15/7}$ while $N^\kk=N^2$. The volume term must be retained
when summing the estimates for different ranges of $(u,v)$.

The two terms in \eqref{eq:main} have different origins.
Orthogonality accounts for the term proportional to volume. A short
interval about $t_0$ contributes more when the first two derivatives
are small there and $u+v\rho(t_0)$ nearly vanishes. In a symmetric box
one can choose $u$ with the required sign. In a positive box with
$\rho\ge0$, cancellation of this kind is possible only near a zero
of $\rho$ or at small $u,v$. This changes the continuous integral
estimate, and for $10<p<11$ it also requires an amplitude estimate
for the sums on the rational arcs.

\subsection{Organization}

Section~\ref{sec:lower} gives the lower bounds and an example with
zero-one coefficients. After the geometric preparations in
Section~\ref{sec:geometry}, Sections~\ref{sec:broad} and~\ref{sec:local}
give a local moment estimate that keeps track of an upper bound for the
amplitude. Section~\ref{sec:layers} obtains such a bound by differencing
and treats long intervals in the third coordinate. On the remaining
scales Section~\ref{sec:arcs} uses Poisson summation and estimates the
continuous integral where the two rows of the table arise.
Section~\ref{sec:apply} handles the remaining sums by rescaling.
Section~\ref{sec:spacing} specializes the result to \eqref{eq:spacing}
and proves the comparison with integer tuples.

\subsection{Notation}

We use the following conventions.
\begin{itemize}
\item All integrals use Lebesgue measure. Our Fourier kernel is $e(-X\cdot\xi)$.
\item We write $A\lesssim B$ if $A\le C'B$ with $C'$ allowed to depend on
\eqref{eq:class} and fixed compact parameter ranges, and $A\sim B$ for both
inequalities. Further dependencies are shown by subscripts or stated explicitly.
\item We may take smaller positive exponents in intermediate bounds with an
$N^\eps$ loss. Dyadic partitions are half-open, with the final endpoint
assigned to the last interval.
\end{itemize}

\section{Lower bounds}\label{sec:lower}

\subsection{Projection onto short intervals}

The volume lower bound in the introduction holds for all $U,V$.
For later use, whenever $U\gtrsim N^3$ we have
\begin{equation}\label{eq:wide}
N^\kk\loss\lesssim UV .
\end{equation}
For $p\ge7$ this follows from $\loss\le V$ and $\kk\le3$.
For $6\le p\le7$ use $U^{(p-4)/3}\gtrsim N^{p-4}\ge N^\kk$.
This proves the whole lower bound for such $U$.

We use the disjoint blocks of \cite[Section~8]{Dem} with smooth projections
in the first variable. Write $S=S_{I_*}$.
For $0<h\le1$ choose $\sim h^{-1}$ centers $t_j$ separated by
a fixed multiple of $h$ in a fixed interior subinterval. Choose a nonnegative
smooth function $\chi$, equal to one near zero, so that
$\chi((t-t_j)/h)$ have disjoint supports in this subinterval.
All implicit constants here may depend on the subinterval. With $S_j$
the sum obtained from $S$ by these weights, we have
\begin{equation}\label{eq:projection}
\sum_j\int_\Omega |S_j|^p\lesssim \int_\Omega |S|^p,\quad p\ge2 .
\end{equation}
Indeed, fix the last three variables. On the first circle of length $N$
the operator with multipliers $\chi((n/N-t_j)/h)$ maps $L^2$ to
$\ell^2(L^2)$ by disjointness. It maps $L^\infty$ to
$\ell^\infty(L^\infty)$ since the kernels are periodizations of
modulated dilates of a fixed Schwartz kernel with bounded $L^1$ norm.
Interpolate on the product with counting measure and integrate in
the other variables. Writing $\mathcal J$ for the index set of the blocks, the endpoint maps take
values in $L^2(\mathcal J\times[0,N])$ and
$L^\infty(\mathcal J\times[0,N])$ with counting measure in $j$. Interpolation therefore gives the sum of $p$th powers
in \eqref{eq:projection}. The regions of large values in physical space
may overlap.

For each center consider $f(t)=X\cdot\gam(t)$. For fixed $u,v$, the
conditions
$$
|f'(t_j)|\le c h^{-1},\quad |f''(t_j)|\le c h^{-2}
$$
hold for suitable representatives of $(X_1,X_2)$ on a set of measure
$\gtrsim h^{-3}$ in the first two periods. In fact one first chooses
$X_2$ in an interval of length $c h^{-2}$, then $X_1$ in an interval
of length $2c h^{-1}$. These lengths do not exceed the periods for
$Nh\ge1$ and small $c$. Changing representatives adds integers to
the phases at the sampling points. If also
$$
|u+v\rho(t)|\lesssim c h^{-3}
$$
on the support of the block, Taylor's formula bounds the phase variation
there by $1/10$ for sufficiently small $c$. Thus $|S_j|\gtrsim Nh$,
provided $Nh$ is sufficiently large. A fixed small box about the
origin intersected with $\Omega$ also gives $\int_\Omega |S|^p\gtrsim N^p$.
Indeed, the oscillation on $\dom$ is small there by the first derivative
bounds. For bounded $N$ the volume term already controls $N^p\loss$
since $\loss\le UV$.

\subsection{The three block lengths}

Assume now $U\le N^3$. In the first two choices of $h$ below, if
$Nh$ stays below the fixed constant required for the block estimate,
then $U\gtrsim N^3$ and \eqref{eq:wide} suffices. In the third choice
$Nh\ge N^{1/4}$.

For $6\le p\le7$ take $h=U^{-1/3}$ and
$0\le u\le cU,\ 0\le v\le cV$. Since $U\ge V$ and $\rho$ is bounded,
the preceding argument applies. By \eqref{eq:projection} the lower bound is
$$
h^{-1}(Nh)^p h^{-3}UV=N^p VU^{(7-p)/3}
$$
up to a constant. For the second row and $7\le p\le10$, take
$h=V^{-1/3}$ and $0\le u,v\le cV$. The result is
$h^{-1}(Nh)^ph^{-3}V^2=N^p V^{(10-p)/3}$.

For the first row and $7\le p\le11$ take $h=V^{-1/4}$.
Choose $c_1V\le v\le2c_1V$ and
$0\le u+v\rho(t_j)\le c_2 h^{-3}$ with $c_1,c_2$ sufficiently small.
These points lie in the symmetric box since $h^{-3}\le V\le U$.
For the positive box use an interior interval where $\rho$ is strictly
negative, so that $u\ge0$. The Lipschitz bound for $\rho$ gives the
required third derivative bound throughout the block since $Vh=h^{-3}$.
The resulting lower bound is
$$
h^{-1}(Nh)^ph^{-3}Vh^{-3}=N^p V^{(11-p)/4}.
$$
Together with the small box at the origin, these estimates give
all lower bounds in \eqref{eq:main}.

\begin{remark}\label{rm:subsets}
For $7<p<11$ set $U=N^a$, $V=N^b$ with $a\ge b>0$ and $a+b=\kk$.
Replacing intervals by arbitrary subsets can destroy the improvement
in the second row. Take $\phi=t^3,\ \psi=t^4$.
Use the preceding construction with
$-c_2h^{-3}\le u+4t_jv\le0$ to place the lower bound in the quadrant
$-U\le u\le0,\ 0\le v\le V$. Thus the coefficients
$c_n=e(-U\phi(n/N))$ give the same lower bound on the positive box.
For $|c_n|=1$,
$$
c_n=\frac12\int_0^{2\pi}\exp(\mathrm i\theta)
\one_{\{\operatorname{Re}(c_n\exp(-\mathrm i\theta))>0\}}\,d\theta .
$$
By Minkowski's inequality some choice of $\theta$ gives zero-one
coefficients whose moment is at least $\pi^{-p}$ times that weighted
moment. The first-row power then exceeds the second-row power.
\end{remark}

\section{Geometry of the curve and the projected cone}\label{sec:geometry}

\subsection{Normalizations and transversality}

We use \eqref{eq:class} on bounded intervals. Write $\mathcal R_h f(t)$
for the remainder after subtracting the quadratic Taylor polynomial
at $h$. Under $t=h+\sigma y$ with $0<\sigma\le1$ define
\begin{equation}\label{eq:rescale}
\phi_I(y)=\sigma^{-3}\mathcal R_h\phi(t),\quad
\psi_I(y)=\sigma^{-4}\mathcal R_h(\psi-\rho(h)\phi)(t),\quad
\gam_I(y)=(y,y^2,\phi_I(y),\psi_I(y)).
\end{equation}
The index $I$ specifies $h,\sigma$. On bounded $y$ intervals the
normalized phases satisfy \eqref{eq:class} with uniform constants,
since $\phi_I'''(y)=\phi'''(t)$ and
$$
\frac{\psi_I'''(y)}{\phi_I'''(y)}
=\frac{\rho(t)-\rho(h)}{\sigma}.
$$
The derivative in $y$ of this ratio is $\rho'(t)$.
The fourth derivatives after rescaling are $\sigma\phi^{(4)}(t)$ and
$\psi^{(4)}(t)-\rho(h)\phi^{(4)}(t)$, respectively. The derivatives of orders
one and two vanish at $y=0$ and are bounded by integration. With
$P_X(t)=X_2t^2+X_3\phi(t)+X_4\psi(t)$ the physical transformation is
\begin{equation}\label{eq:transform}
D_I X=\left(\sigma(X_1+P_X'(h)),\ \sigma^2P_X''(h)/2,\
\sigma^3(X_3+\rho(h)X_4),\ \sigma^4 X_4\right).
\end{equation}
The matrix is upper triangular with diagonal entries
$\sigma,\sigma^2,\sigma^3,\sigma^4$. Thus its determinant is $\sigma^{10}$, and
$X\cdot\gam(t)=X\cdot\gam(h)+D_I X\cdot\gam_I(y)$.
Subintervals will be normalized directly from the initial curve,
so no iteration of the constants in \eqref{eq:class} occurs.

The frame $v_j(t)=\gam^{(j)}(t)/j!$, $1\le j\le4$, has a uniformly
bounded inverse. Indeed its determinant is a fixed nonzero multiple
of $(\phi''')^2\rho'$. Let $\gam_m$ be the first $m$ coordinates for
$m=3,4$. If $t_1,\ldots,t_m$ lie in fixed separated intervals, the
Jacobian of
$$
(t_1,\ldots,t_m)\longmapsto\sum_{i=1}^m\gam_m(t_i)
$$
has absolute determinant bounded below. Otherwise at a singular tuple
a nonzero linear combination of $1,t,\phi',\psi'$ for $m=4$ would
have four distinct zeros. After two applications of Rolle's theorem
this contradicts the strict monotonicity of $\rho$ or the nonvanishing
of $\phi'''$. For $m=3$ omit $\psi'$ and use three zeros.
Uniformity follows by compactness in $C^3$ after subtraction of
constant terms. A limit of the ratios retains
$|\rho(t)-\rho(s)|\gtrsim|t-s|$. A finite subdivision thus makes each
of these maps bi-Lipschitz on each smaller box, with bounds depending
on the separation. Indeed one may freeze the derivative on a convex
box where its variation is less than half its least singular value at the center.

\subsection{Two forms of sixth moment decoupling}

We use the parabola and cone cases of the Bourgain--Demeter theorem
\cite[Theorems 1.1 and 1.2]{BD}. For a decomposition into caps of
parameter length $s$ at normal thickness $s^2$ the bound we need is
\begin{equation}\label{eq:dec}
\left\|\sum_I g_I\right\|_6
\lesssim_\eta s^{-\eta}
\left(\sum_I\|g_I\|_6^2\right)^{1/2},\quad \eta>0 .
\end{equation}
For the parabola in $\R^2$ the parameter is the first coordinate.
For a three-dimensional cone we use this estimate on
$$
\{(\xi_1,\xi_2,\xi_3)=u(1,t,F(t)):1\le u\le2\},
\quad \|F\|_{C^3}\lesssim1,\quad |F''|\gtrsim1 .
$$
In this case the caps have $t=\xi_2/\xi_1$ in intervals of length
$O(s)$ and $|\xi_3/\xi_1-F(t)|\lesssim s^2$. The intervals are drawn
from a grid of spacing $s$. Fixed enlargements cost a fixed constant
in addition to the indicated loss.

For completeness, when $F(t)=t^2$, the map
$(x,y,z)\mapsto(x-z,2y,x+z)$ takes the cone to a circular cone.
The angle is $2\arctan t$ and the radius is $u(1+t^2)$.
A bounded number of radial subdivisions and dilations place this
strictly inside the standard radial truncation, including the support error. The projections defining this subdivision
can be smooth functions of $x+z$ with uniformly integrable kernels
in that variable. After taking a sufficiently large fixed multiple of
the canonical scale, two angular grids shifted by half a cell ensure
that each cap lies in one of the resulting sectors. Coloring by a
bounded number of classes separates distinct caps assigned to one
sector. Thus the sharp sector projections of a sum in each class
recover the individual terms. For the parabola first place the
parameter range inside the truncation by a fixed affine normalization.
With cap length $As$, $A$ a large fixed constant, all projection
boundaries in the overlapping cover lie on a grid of spacing $As/2$.
Use this grid and its translate by $As/4$, induced by a shear and
translation preserving the parabola. Assign each input to a grid
whose boundaries it avoids and color to separate inputs in a cap.
Each projection in one color then returns a whole input or zero and
each input is counted a bounded number of times.

For general $F$ begin with a fixed small dyadic interval length $h_0$.
In each interval of length $h$ approximate $F$ by its quadratic
Taylor polynomial at the center. The error, including the original
thickness, is $O(h^3+s^2)$. Use a dyadic child length
$h'\sim\max(h^{3/2},s)$, ending at $s$. Subtract the affine Taylor
terms by a linear map, rescale the parameter by $h^{-1}$ and the
quadratic coordinate by $h^{-2}$, and divide by the nonzero quadratic
coefficient. This gives quadratic cone caps at scale $h'/h$ with
fixed enlargement. Apply \eqref{eq:dec} to the sums on these children.
At the next stage use the original frequency sets again. The constants
in the enlargements thus remain bounded. There are
$O(\log\log(4/s))$ stages and their ratios telescope. At each stage use exponent $\eta/2$. Since the ratios telescope,
the total loss is at most
$$
C_\eta^{O(\log\log(4/s))}\prod_h(h/h')^{\eta/2}
\lesssim_\eta s^{-\eta}.
$$
The estimate for $s$ bounded below follows by the triangle inequality.
The same argument allows a fixed small extension of the parameter
interval by the endpoint Taylor polynomials.

\section{A broad estimate on boxes}\label{sec:broad}

\subsection{The model}

Take $J\ge2$ dyadic, $T\ge J^2$ and $0<W\le T$. Suppose the
parameter interval is $[0,1]$. For each dyadic $\theta$ of length $J^{-1}$
let $f_\theta$ be a Schwartz function with Fourier support in the
$C/T$ neighborhood of $\gam(\theta)$ and with
$$
|f_\theta(X)|\le(1+|X|/T)^{-10}.
$$
It is enough to take the functions indexed by four fixed, pairwise
separated dyadic intervals $T_1,\ldots,T_4$ and to set the rest equal
to zero. Write $F_i=\sum_{\theta\subset T_i} f_\theta$.
Let $\mathcal B$ be a box of side lengths $T,T,T,W$ parallel to
the coordinate axes.

\begin{proposition}\label{pr:broad}
Let $10\le p\le12$, $d=\kk-2=(p-10)/2$. Suppose that
$\mathcal E\subset\mathcal B$ is measurable and
$\min_i|F_i|\le J\sqrt g$ on $\mathcal E$ for some $g>0$. Then
\begin{equation}\label{eq:broad}
\int_{\mathcal E}\min_{1\le i\le4}|F_i|^p
\lesssim_\eps J^{p/2+\eps} T^3
\left(W+\frac{J^\kk}{T}\min(1,W)g^d\right).
\end{equation}
The constant may also depend on the four fixed intervals.
\end{proposition}

For $g=1$, $W\ge1$ and $11\le p\le12$, the right side has the
order obtained in \cite[Proposition~3.1]{Wang}. We retain the small
factor $\min(1,W)$ because after normalization the fourth interval
can be shorter than one. The power of $g$ records how far the measured
amplitude is below the trivial bound. We adapt the pruning argument
of \cite[Sections~4--7]{Gli}, projecting to three coordinates for the
high frequency estimate.

Let $\lambda$ run over dyadic amplitudes between $\sqrt J$ and $2J$,
set $H=\lambda^2/J$ and let
$$
X_\lambda=\{X\in\mathcal E:\min_i|F_i(X)|\ge\lambda\}.
$$
On every slice of fixed $X_4$ the sum of squared $L^2(\R^3)$ norms
of the $f_\theta$ is $O(JT^3)$. Bounded overlap in the first Fourier
coordinate gives the same bound for each $F_i$. Hence the range below
$2\sqrt J$ contributes $O(J^{p/2}T^3 W)$.

Choose a small parameter $\zeta>0$ and write $Q=J^\zeta$.
In \eqref{eq:dec} we shall always use $0<\eta\le\zeta$.
For large enough $J$ choose dyadic scales
$$
1=R_0<R_1<\cdots<R_m=J,\quad
Q^{1/3}\le R_{j+1}/R_j\le 2Q,\quad m=O(1/\zeta).
$$
For example, divide the integer $\log_2 J$ into nearly equal parts.
We take $R_1$ large enough that its grid refines the four intervals.
We write $X\lessapprox Y$ in this section for
$X\le C_\zeta Q^{C_*}Y$, with the permitted dependences above and
an absolute exponent $C_*$ independent of $\zeta$.
In particular, $(C_\zeta)^m$ is allowed in the constant.
We specify where powers of $Q$ are incurred. Bounded $J$ can always
be treated by the triangle inequality.

\subsection{Pruning and stopping}

For an interval $I$ of length $R^{-1}$, $R=R_j$, with center $t_I$,
use the symmetric box
$$
B_I=\left\{\sum_{a=1}^4 b_a v_a(t_I):
|b_a|\le d_a(R)=\max(R^{-a},T^{-1})\right\}
$$
and the dual norm $r_I(X)=\sum_a d_a(R)|X\cdot v_a(t_I)|$.
For a child $I'$ in the next grid,
$B_{I'}\subset C B_I$ and $\gam(t_{I'})-\gam(t_I)\in C B_I$.
Indeed, expand $v_a$ through $v_3$ about $t_I$ with error
$O(R^{a-4})$ for $a\le3$. When multiplied by $d_a(R_{j+1})$ this
error is $O(d_4(R))$. The fourth frame vector only requires a uniform
bound. The same inclusion gives $r_{I'}\lesssim r_I$.

Let $w_I$ be the probability density proportional to
$(1+r_I)^{-100-10(m-j)}$. Let $\chi_I$ be a nonnegative Schwartz
probability kernel adapted to the same dual box with Fourier support
in $B_I$. One obtains it by scaling the square modulus of a fixed
Schwartz function of small Fourier support.
Starting with $u_\theta=h_\theta=f_\theta$, define
\begin{equation}\label{eq:prune}
u_I=\sum_{I'\text{ child of }I}h_{I'},\quad
W_I=w_I*|u_I|^2,\quad
h_I=u_I\left(\chi_I*\one_{\{W_I\le A^2\}}\right),
\quad A=C_0 J/\lambda
\end{equation}
on the coarser grids down to $R_1$. Also define $W_\theta$ by the
same convolution. The Fourier supports of $u_I,h_I$ lie in
$\gam(t_I)+C_m B_I$ by the inclusions above. The input at scale $J$
satisfies the same assertion by Taylor expansion. The smoothed spatial
cutoff in \eqref{eq:prune} has bounded derivatives of all orders and
Fourier support in $B_I$ in the distributional sense.

A reproducing kernel for that frequency box and Cauchy--Schwarz give
$|u_I|^2\lesssim_m W_I$. For $d=100+10(m-j)$,
$$
W_I(X)\le(1+r_I(X-Y))^d W_I(Y).
$$
It follows that
\begin{equation}\label{eq:height}
|h_I|\lesssim_m\min(J/R,A),\quad
|u_I-h_I|\lesssim_m W_I/A .
\end{equation}
For the first bound insert the estimate for $|u_I(X)|$ from a good
point $Y$ in the convolution and integrate the polynomial weight against
$\chi_I$. For the second bound insert also $1\le W_I(Y)^{1/2}/A$
on the bad set, and compare $W_I(Y)$ with $W_I(X)$. The bound $J/R$
follows directly by summing absolute values. For the finest level take
$C_0\ge2$.

Set $G_j=\sum_{|I|=1/R_j} W_I$ and $a_j=C_1^{m-j+1}$. We have
$G_m\le J$ and $G_j\lesssim_m Q G_{j+1}$. Indeed, by the child
count and Cauchy--Schwarz it suffices to use
$w_I*|h_{I'}|^2\lesssim_m W_{I'}$. This follows by the weight comparison
since $r_{I'}\lesssim r_I$ and the exponent of the parent exceeds that
of the child by ten.

For each point of $X_\lambda$ take the largest $j\ge1$ with
$G_j>a_jJ$, or $j=0$ if there is none. Denote the level sets of this
choice by $X_j$. For $j\ge1$ write $R=R_j$ and
$U_i=\sum_{I\subset T_i,\, |I|=1/R}u_I$. At points of $X_j$ we have
\begin{equation}\label{eq:stop}
\min_i|U_i|\ge9\lambda/10,\quad G_j\lesssim_{m,C_1} QJ,\quad
H\lesssim_{m,C_1} QR .
\end{equation}
Indeed the sum of the errors in \eqref{eq:height} over finer levels
is at most $C_m J\sum_{l>j}a_l/A$, at most $\lambda/10$ for $C_0$
large enough after $C_1$ is fixed. The last estimate follows by
Cauchy--Schwarz over $I$. For $X_0$ use the sums at $R_1$ instead.
Then $H\lesssim_{m,C_1} Q$, so the slice $L^2$ estimate for the original
sums gives $\lambda^p |X_0|\lessapprox J^{p/2}T^3W$.

\subsection{Two local orthogonality estimates}

For $j\ge1$ let $Y$ be the union of grid cubes of side $R$ meeting
$X_j$. At fixed fourth coordinate $x_4$, let $Y'(x_4)$ be the union of
three-dimensional grid cubes of side $R$ meeting the corresponding
slice $X_j(x_4)$. These covers are chosen independently. Then
\begin{equation}\label{eq:localortho}
H^4|X_j|\lessapprox |Y|,\quad
H^3 |X_j(x_4)|\lessapprox |Y'(x_4)|.
\end{equation}
For the first inequality take a cube $D$ in the cover and a selected
point $X_0$ in it. Multiply $\prod_i U_i$ by a Schwartz cutoff of
Fourier width $O(1/R)$ majorizing one in modulus on $D$.
After expansion the products have Fourier support within $O_m(1/R)$
of the corresponding sums of four curve points. The transversality
in Section~\ref{sec:geometry} bounds the overlap by a constant.
Plancherel therefore gives
$$
\int_D\prod_{i=1}^4 |U_i|^2
\lesssim_m |D|\prod_{i=1}^4
\sum_{\substack{I\subset T_i\\ |I|=1/R}} W_I(X_0)
\lessapprox |D|J^4 .
$$
Here the cutoff decay absorbs the cost of comparing $W_I(X)$ with
$W_I(X_0)$, since $r_I(X-X_0)\lesssim |X-X_0|/R$. Summation and
\eqref{eq:stop} prove the first estimate. The second uses three of
the four factors and the projected curve $\gam_3$, with the same stopping
rule and the same comparisons on the slice.

\subsection{The high frequency estimate}

Expand $G_j$ using \eqref{eq:prune}. The terms in $W_I$ from children
whose grid indices differ by at most $C_2$ have total modulus, summed
over all $I$, at most $C_{m,C_2}G_{j+1}$. This follows by bounding
each product by half the sum of squares and comparing the parent and
child weights as above. Choose $C_2$ sufficiently large in terms of the
frequency support constants, then $C_1$ large in terms of $m,C_2$.
On any cube of either cover $G_j$ is comparable to its value at the
selected point, and the same holds for $G_{j+1}$. Hence the remaining
sum $Z$ satisfies $|Z|\gtrsim_m J$ throughout both covers.
The choice of $C_0$ in \eqref{eq:height} can be made last.

Set $E=T/R$ and $M=\min(R/H,J/R)$. The estimate we need is
\begin{equation}\label{eq:high}
\sup_{x_4}\int_{\R^3}|Z(X',x_4)|^6\,dX'
\lessapprox
\frac{R^4}{\min(E,R^2)}\,R(J/R)^6 M^3 T^3 .
\end{equation}
To prove it, write $\|v\|_{r,*}=\sup_{x_4}\|v(\cdot,x_4)\|_{L^r(\R^3)}$.
For the children $I'$ of the current level,
\begin{equation}\label{eq:child}
\sum_{I'}\|h_{I'}\|_{6,*}^6\lessapprox (J/R)^2 JT^3,\quad
\sum_{I'}\|h_{I'}\|_{12,*}^{12}
\lessapprox R(J/R)^6 M^3 T^3.
\end{equation}
For the first inequality apply parabola decoupling at each finer step
to the sum of children in a parent of length $1/V$. Projection on
the first two coordinates puts the children in fixed enlargements
of parabola caps of length $1/V'$, where $V'$ is the next scale,
because $T\ge J^2$. Parabolic rescaling of the parent gives scale $V/V'$.
Apply \eqref{eq:dec} on the first two variables and Minkowski in the
third, then take the supremum in the fourth. Passing to the sixth
powers costs at most $C_{m,\eta}(V'/V)^{2+6\eta}$. The factors telescope
over all levels, with $C_{m,\eta}^m$ independent of $J$. Use
$|h_I|\le|u_I|$ and the input decay at the finest scale.
For the second inequality \eqref{eq:height} gives
$$
\|h_{I'}\|_\infty^2\lesssim_m
\min\{(J/R)^2,J/H\}=(J/R)M .
$$
Multiplying the sixth moment bound by $((J/R)M)^3$ gives
$R(J/R)^6 M^3 T^3$, as required.

Fix the two positions of the children relative to the parent and write
$z_I=w_I*(h_{I'}\overline{h_{I''}})$ for the corresponding term of $Z$.
There are $O(Q^2)$ position pairs. Young's inequality in the mixed
norm and H\"older give
\begin{equation}\label{eq:pieces}
\sum_I\|z_I\|_{6,*}^6\lessapprox R(J/R)^6 M^3 T^3 .
\end{equation}
Taking the supremum before summing in \eqref{eq:child} allows for
the fact that the four-dimensional convolutions depend on $I$.

At a fixed $x_4$ project the frequency support onto the first three
coordinates and change frequency variables to
$\nu=(R\xi_1,R\xi_2/2,R\xi_3)$. Write $t=t_I$. On the support
of each term we have
\begin{equation}\label{eq:conegeom}
\begin{aligned}
c_m/Q&\le|\nu_1|\le C_m,\quad |\nu_2-t\nu_1|\lesssim_m R^{-1},\\
|\nu_3-\phi'(t)\nu_1-\phi''(t)(\nu_2-t\nu_1)|
&\lesssim_m R^{-2}+E^{-1}.
\end{aligned}
\end{equation}
The lower bound uses the child separation and the first-coordinate
support width $O_m(1/R_{j+1})$. For the other bounds subtract the
child frequencies in the parent frame. The coefficient of $v_2$
has size $O_m(R^{-2})$ and the remaining error after $v_2$
is $O_m(R^{-3}+T^{-1})$ before the change of variables.
Convolution does not enlarge frequency support.

Let $s=\max(R^{-1},E^{-1/2})$. Split into signs and dyadic ranges
of $\nu_1$ by smooth multipliers with uniform $L^1$ kernel norms.
After common scalar dilation to a fixed positive radius range, write
$u=\nu_2/\nu_1$. Then
$$
|u-t|\lesssim_m Q/R,\quad
|\nu_3/\nu_1-\phi'(u)|\lesssim_m Q^2s^2
$$
by \eqref{eq:conegeom} and Taylor's formula. In the small angle case
use the fixed extension of $\phi'$ near the endpoints.
Group the parameters in intervals of length $S\sim C_m' Qs$,
with $C_m'$ sufficiently large. When $S$ is small, apply
\eqref{eq:dec} with $F=\phi'$ to the groups, using
$|\phi'''|\gtrsim1$. After conversion to sixth powers the cost is
$O_\eta(S^{-2-6\eta})$. If $C_m' Qs$ is bounded below, use one group
and take $S=1$.

Within a group there are $O(RS)$ terms. Their slope strips
$|\nu_2-t\nu_1|\lesssim_m Q/R$ at normalized radius have overlap
$O_m(Q)$. Smooth cutoffs in $\nu_1$ and $\nu_2-t\nu_1$, equal
to one on the respective supports, have bounded convolution norms.
The summation operator with these cutoffs has norm $O_m(Q^{1/2})$
from $\ell^2(L^2)$ to $L^2$ and $O_m(RS)$ from
$\ell^\infty(L^\infty)$ to $L^\infty$. At exponent six the interpolation weights are $1/3$ on the $L^2$ bound
and $2/3$ on the $L^\infty$ bound.
The sixth power of the resulting norm is bounded by
$C_m(Q^{1/2})^2(RS)^4=C_m Q(RS)^4$. Combining the two steps gives a cost
$\lessapprox R^4s^2$, including the one-group case.
Jacobians cancel from both sides. One can first multiply by a band-limited
Schwartz cutoff tending to one for terms with only polynomial decay,
using fixed support margins and passing to the limit in $L^6$.
Now \eqref{eq:pieces} proves \eqref{eq:high}, since the radial sums
and the $O(Q^2)$ choices of positions cost only a fixed power of $Q$.

\subsection{Summing the stopping sets}

The fourth coordinates of points of $Y$ lie in an interval of length
$O(W+R)$. For the three-dimensional covers we integrate only over
the original interval of length $W$. Apply \eqref{eq:high} to both
covers and use \eqref{eq:localortho}. We obtain
\begin{equation}\label{eq:X}
|X_j|\lessapprox T^3
\frac{M^3}{R\min(E,R^2)}
\min\{(W+R)H^{-4},WH^{-3}\}.
\end{equation}
If $T\ge R^3$, the second alternative and $M\le R/H$ give
$|X_j|\lessapprox T^3 W H^{-6}$.
If $T<R^3$, \eqref{eq:X} instead gives
$$
T^{-3}H^{p/2}|X_j|\lessapprox T^{-1}
\min\{(W+R) H^{\kk-1} M^3,\ W H^\kk M^3\}.
$$
On nonempty levels $1\le H\le Jg$ and $H\lesssim J$. We have
$$
H^{\kk-1}M^3=(HM)^{\kk-1}M^{4-\kk}
\le R^{2\kk-5}J^{4-\kk}\le J^2\le T,
$$
since for $\kk\le5/2$ the power of $R$ is nonpositive and
$4-\kk\le2$. For $\kk\ge5/2$ the same product is bounded by
$J^{2\kk-5+4-\kk}=J^{\kk-1}\le J^2$. Also $HM^2\le J$ and $RM\le J$, so
$$
\begin{aligned}
RH^{\kk-1}M^3 &=(RM)(HM^2)H^d\le J^\kk g^d,\\
H^\kk M^3 &=(HM^2)^{3/2}H^{1/2}H^d\lesssim J^\kk g^d .
\end{aligned}
$$
Use the four-dimensional cover if $W\ge1$ and the slice bound if
$W<1$. Since $p/2\le6$, both regimes of $T$ now give
$$
H^{p/2}|X_j|\lessapprox T^3
\left(W+\frac{J^\kk}{T}\min(1,W)g^d\right).
$$
Summing over the stopping levels and the dyadic amplitudes proves
Proposition~\ref{pr:broad}. In the convention $\lessapprox$,
the powers of $Q$ from child counts, transversality, radial subdivision
and interpolation were used a bounded number of times. The recursive
parabola estimate used only the telescoping power and a constant
depending on $m,\eta$. Taking $\eta,\zeta$ small absorbs these losses
and the amplitude logarithm.

\section{A local estimate with short sums}\label{sec:local}

\subsection{The neighborhood hypothesis}

Let
$$
F(X)=\sum_\nu c_\nu e(X\cdot\gam(t_\nu)),\quad
t_\nu\in[0,1],\quad \sum_\nu|c_\nu|\le N^{C_2'} .
$$
For a parameter interval $I$ denote the subsum by $F_I$.
Use half-open partitions with the final endpoint assigned to the
last interval. The parameter $N$ here is a size bound and need not
equal the number of terms. In this section constants may depend on
the fixed exponent $C_2'$.
Let $J\ge1$ be a dyadic integer, $J^2\le T\le N^{C_2'}$ and $0<W\le T$.
Let $\mathcal U$ be a measurable subset of a box of side lengths
$T,T,T,W$.
For each dyadic $I=[h,h+\sigma]\subset[0,1]$ with $J_I=J\sigma\ge1$
let $T_I=T\sigma^2$. Set
$$
F^I(Z)=\sum_{t_\nu\in I} c_\nu
e\left(Z\cdot\gam_I((t_\nu-h)/\sigma)\right).
$$
Here $\gam_I$ and $D_I$ are as in \eqref{eq:rescale}--\eqref{eq:transform}.
The modulus of $F^I(D_I X)$ equals $|F_I(X)|$.

\begin{proposition}\label{pr:local}
Assume that for a fixed $c_0>0$, every $I$ as above and every
$X\in\mathcal U$, the sum $F^I$ restricted to any parameter interval
of length at most $1/J_I$ satisfies
\begin{equation}\label{eq:hyp}
|F^I_{\rm sub}(Z)|\le\Lambda
\quad\text{whenever}\quad |Z-D_I X|_\infty\le c_0 T_I,
\quad \Lambda\ge N^{-C_2'}.
\end{equation}
For each dyadic length $\sigma\in[1/J,1]$ suppose $g_\sigma>0$ satisfies
\begin{equation}\label{eq:amp}
|F_{I'}(X)|\le \Lambda J_I\sqrt{g_\sigma}
\quad(X\in\mathcal U,\ I'\subset I,\ |I|=\sigma),
\end{equation}
where $I$ is as above and $I'$ is any subinterval.
For $10\le p\le12$ let $d=\kk-2$ and
$$
\mathcal A=\sup_\sigma
\sigma^{2\kk-5}\min(1,W\sigma^4)g_\sigma^d .
$$
Then
\begin{equation}\label{eq:local}
\int_{\mathcal U}|F|^p
\lesssim_{\eps,c_0}N^\eps \Lambda^p J^{p/2}T^3
\left(W+\frac{J^\kk}{T}\mathcal A\right).
\end{equation}
For $6\le p\le10$ the conclusion under \eqref{eq:hyp} alone is
\begin{equation}\label{eq:local10}
\int_{\mathcal U}|F|^p
\lesssim_{\eps,c_0}N^\eps \Lambda^p J^{p/2}T^3 W .
\end{equation}
\end{proposition}

For the quartic moment curve, \cite[Lemma 4.1]{FFGH} uses short sums
on an enlarged concentric cube. The local estimate of \cite[Proposition~4.1]{Wang}
treats $11\le p\le12$. Here the neighborhoods in \eqref{eq:hyp}
may reach outside the initial box under $D_I^{-1}$,
and we will verify the condition at each scale. The estimate \eqref{eq:amp}
is needed only on $\mathcal U$. We may always use $g_\sigma=1$
by partitioning each subinterval into at most $J_I$ short intervals.

\subsection{Proof of Proposition~\ref{pr:local}}

We first prove the broad estimate used at a node. For this paragraph
let $J,T,W$ denote the parameters of the normalized node. Let
$F_i$ be its subsums over four fixed separated dyadic intervals.
Suppose that ordinary subsums over intervals of length at most $1/J$
are bounded by $\Lambda$ throughout the $c_0 T$ neighborhood of the
measured set $\mathcal U$ and $\min_i|F_i|\le\Lambda J\sqrt g$
on $\mathcal U$. We show that
$$
\int_{\mathcal U}\min_i|F_i|^p
\lesssim_{\eps,c_0} N^\eps \Lambda^p J^{p/2}T^3
\left(W+\frac{J^\kk}{T}\min(1,W)g^d\right)
$$
for $10\le p\le12$. Fix a small $\xi>0$.
When $J\lesssim N^{2\xi}$ simply sum the short interval bounds.
Otherwise cover the box by $O_{c_0}(N^{4\xi})$ boxes of side
$\ell=c T N^{-\xi}$ in the first three coordinates and
$\min(W,\ell)$ in the fourth. Keep only boxes meeting $\mathcal U$
and choose a measured point in each. Use a Schwartz cutoff centered
there at scale $\ell$ with Fourier width $O(1/\ell)$, majorizing one
in modulus on the box. Translate the chosen point to the origin.
This preserves Fourier supports and centers the cutoff decay in the
coordinates of Proposition~\ref{pr:broad}.

Group the parameters at dyadic scale $1/J_*$, with
$J_*\sim c' J N^{-\xi}$ and $c'$ small, so that $J_*^2\le\ell$.
For sufficiently large $N$ this grid refines all four fixed intervals.
For bounded $N$ the short interval bounds suffice.
Inside the neighborhood the subsum on each such interval is bounded
by $O(N^\xi\Lambda)$ by subdivision. Outside it the cutoff absorbs
$N^{C_2'}/\Lambda$ by its rapid decay since the scaled distance
is at least a constant times $N^\xi$. After division by a constant
times $N^\xi\Lambda$ the resulting terms have the decay and Fourier
support in Proposition~\ref{pr:broad}.
Since the cutoff is bounded, the normalized minimum on the measured
part of the small box is at most $C J_*\sqrt g$. Apply that proposition
with $C^2 g$ and fourth width $W_*=\min(W,\ell)$. Both $W_*$
and $\min(1,W_*)$ are bounded by the corresponding quantities for $W$,
and $J_*^\kk/\ell\lesssim J^\kk/T$. The number of boxes and all
normalizations cost at most $N^{O(\xi)}$. Choosing $\xi$ sufficiently
small and taking a smaller exponent in Proposition~\ref{pr:broad}
proves the broad bound.

We now return to the original parameters. Take a large fixed dyadic
integer $K$. Split a parent parameter interval $I$ into $K$ children
of equal length whenever $J_I\ge K$. If there are four children
separated pairwise by at least one child length whose absolute sums
are each at least $|F_I|/(2K)$, bound $|F_I|^p$ by $(2K)^p$ times
their minimum to the power $p$. Otherwise the children above that
threshold lie in at most nine positions, by choosing a maximal separated
subfamily. Their absolute sums add up to at least $|F_I|/2$. Hence
the remaining bound for $|F_I|^p$ is $C_p$ times the sum of the
children's $p$th powers, with $C_p$ independent of $K$.

For a node of length $\sigma$, the image of the original box under
$D_I$ has coordinate widths bounded by constant multiples of
$$
T\sigma,\quad T\sigma^2,\quad T\sigma^3,\quad W\sigma^4.
$$
Cover it by $O(\sigma^{-1})$ boxes with first three widths
$T_I=T\sigma^2$ and fourth width $W_I'=W\sigma^4$. These choices
satisfy $T_I\ge J_I^2$ and $0<W_I'\le T_I$. Apply the broad bound for
$F^I$ to the part of $D_I\mathcal U$ in each such box for each choice
of four separated children. Conditions \eqref{eq:hyp} and \eqref{eq:amp}
give the required short interval and amplitude bounds respectively.
A terminal node with $1\le J_I<K$ costs only the term proportional
to $W_I'$, by summing at most $K$ short interval bounds.

Counting the $\sigma^{-1}$ nodes at this depth and pulling back by $D_I$,
the common factor relative to $\Lambda^pJ^{p/2}T^3$ is
$$
\sigma^{-1}\sigma^{-1}\sigma^{-10}\sigma^{p/2}\sigma^6
=\sigma^{p/2-6}.
$$
Thus the two contributions at this depth before the recursive constants are
at most $C_{K,\eps}N^\eps$ times
$$
W\sigma^{\kk+1},\quad
\frac{J^\kk}{T}\sigma^{2\kk-5}\min(1,W\sigma^4)g_\sigma^d .
$$
In particular, replacing the fourth width by one at small scales would
lose the factor needed below eleven. The constant $C_{K,\eps}$ is paid
just once on each path, at a broad or terminal node. The remaining
factors contribute at most $C_p^{1+\log_K J}$, where $C_p$ can be
bounded uniformly on this range of $p$. Since $J\le N^{C_2'/2}$,
choose $K$ sufficiently large, decrease the exponent in the broad estimate
and sum over the $O(\log(2N))$ depths to prove \eqref{eq:local}.

At $p=10$, $\kk=2$ and $d=0$. Thus the amplitude assumption can
be supplied by $g_\sigma=1$, and at every node
$$
\frac{J^2}{T}\sigma^{-1}\min(1,W\sigma^4)
\le W\sigma^3\le W .
$$
This proves \eqref{eq:local10} at ten. In particular the argument
for the tenth moment in \eqref{eq:spacing} does not use the
differencing estimate of Section~\ref{sec:layers}. H\"older's inequality with $|\mathcal U|\le T^3W$ proves it
for the remaining exponents. We record also the bound
\begin{equation}\label{eq:width}
\sup_{0<\sigma\le1}\sigma^{-r}\min(1,W\sigma^4)\le W^{r/4},
\quad 0\le r\le4,
\end{equation}
which follows from $\min(1,s)\le s^{r/4}$ for $s>0$.

\section{Amplitude bounds and long intervals}\label{sec:layers}

\subsection{Differencing on the measured set}

We turn to the upper bounds in Theorem~\ref{th:main}. We may take
$I=I_*$. Indeed, normalized convolution in $X_1$ with the
Dirichlet kernel of any integer interval in $I_*$ recovers its
subsum and costs $O(\log(2N))$ on $L^p$ by the geometric sum formula.

Extend the phases a fixed short distance beyond both endpoints by
their fourth degree Taylor polynomials. The extended third derivatives
are affine on each added interval, so
$\phi'''\psi^{(4)}-\phi^{(4)}\psi'''$ is constant there.
Taking the extension short enough keeps $|\phi'''|$ bounded below.
The identity $\rho'=(\phi'''\psi^{(4)}-\phi^{(4)}\psi''')/(\phi''')^2$
then gives the uniform lower bound in \eqref{eq:class}.

For $U\le N^3$ divide $\mathcal R$ into layers
\begin{equation}\label{eq:layer}
Y\le\max(1,|u|,|v|)<2Y,\quad Y=N^y,\quad 1\le Y\le U,
\end{equation}
where $Y$ is dyadic. Define
$$
\vlay=\min(V,Y)=N^\beta .
$$
The fourth coordinate on this layer lies in an interval of length at most
$4\vlay$. In a layer with $V>Y$ an estimate charging the full width $V$
would count frequencies beyond that layer. We will carry $\vlay$
through both the local estimate and the final summation. The two terms
in the desired bound, divided by $N^p$, allow an estimate at each layer
by a constant times $N^\eps(\loss+N^{y+\beta-\kk})$, since
$Y\vlay\le UV$. Split each layer further according as
\begin{equation}\label{eq:largeu}
|u|>C'(1+|v|)
\end{equation}
or not. Here $C'>2+2\|\rho\|_\infty$ on the extended interval.
On \eqref{eq:largeu}, $|u+v\rho(t)|\sim Y$ throughout that interval.
On the complement, $Y\lesssim V$ and hence $\vlay\sim Y$.

\begin{lemma}\label{le:diff}
Suppose \eqref{eq:largeu} holds, $Y\le N^{5/2}$ and $0<l\le1$
with $Nl\gtrsim1$. For any real $A,B_2$ and any interval of length
$O(l)$ in the extended parameter range,
\begin{equation}\label{eq:diff}
\left|\sum_{n/N\text{ in the interval}} w_n
e\left(A\frac nN+B_2\frac{n^2}{N^2}+u\phi(n/N)+v\psi(n/N)\right)\right|
\lesssim Nl\left((Y/N^3)^{1/6}+l^{-1/2}Y^{-1/6}\right)
\end{equation}
provided $\sup_n|w_n|+\sum_n|w_{n+1}-w_n|\lesssim1$.
\end{lemma}

\begin{proof}
By summation by parts we can take unit weights on any subinterval.
With $B_0=Nl$ and $\mu=Y/N^3$, the third derivative of the phase
as a function of the continuous index $n$ has constant sign and
modulus comparable to $\mu$. The second derivative of the difference
with shift $h\ge1$ therefore has modulus comparable to $h\mu$.
The corresponding difference sum is bounded by
$C(B_0\sqrt{h\mu}+(h\mu)^{-1/2})$.
Indeed, when $h\mu$ is small, split the range of its monotone first
derivative according to distance at most $\sqrt{h\mu}$ from an
integer or greater. There are $O(1+B_0h\mu)$ pieces. Each near piece
contains $O((h\mu)^{-1/2})$ indices by the derivative lower bound.
On each other piece the first derivative test for sums gives the same
estimate by telescoping with the reciprocals of $e(\Delta f)-1$,
where $\Delta f$ is the unit increment of the difference phase.
These increments are monotone in a single gap between integers and
the reciprocal has total variation $O((h\mu)^{-1/2})$ there.
For $h\mu$ bounded below use the trivial bound.

Take $H\sim\mu^{-1/3}$. If the summation interval has fewer than
$H$ integers, its length in indices is $O(\min(B_0,H))$, controlled
by $C B_0^{1/2}\mu^{-1/6}$. Otherwise averaging $H$ translates of
the sum, extending the summands by zero and applying Cauchy--Schwarz
bounds its square by
$$
C\left(B_0^2/H+B_0^2\sqrt{H\mu}+B_0(H\mu)^{-1/2}\right).
$$
The first two terms have size $O(B_0^2\mu^{1/3})$ and the last is
$O(B_0\mu^{-1/3})$. Since
$B_0^{1/2}\mu^{-1/6}=Nl^{1/2}Y^{-1/6}$, taking square roots gives
\eqref{eq:diff}.
\end{proof}

\subsection{Long third coordinates}

Fix $N^2\le T\le N^3$, $0<W\le T$. Consider the integral over the
first two periods and a rectangle of widths $T,W$ in the remaining
variables, with arbitrary translations and coefficients of modulus
at most one. Apply Proposition~\ref{pr:local} with $J$ the largest
dyadic integer at most $N$. A fixed normalization \eqref{eq:rescale}
with $(h,\sigma)=(1/2,1/2)$ or $(1,1)$ takes $\dom$ to $[0,1]$.
The image of each box of widths $T,T,T,W$ under \eqref{eq:transform}
is covered by a bounded number of boxes of the same widths. Every
normalized short interval in \eqref{eq:hyp} contains at most a bounded
number of sample points by their spacing. Thus $\Lambda$ can be taken
constant and $g_\sigma=1$ suffices. Both periods are at most $T$.
Repeating them an integral number of times to reach lengths between
$T$ and $2T$, then returning to one period, gives the bound
\begin{equation}\label{eq:long}
C_\eps N^{3+p/2+\eps}\left(TW+J^\kk\mathcal A\right),
\end{equation}
with only the first term needed for $p\le10$. Indeed, the cost of
returning to one period is $O(N^3/T^2)$. For $p>10$, \eqref{eq:width}
gives $\mathcal A\le\max(1,W^{(11-p)/4})$.

If $U\ge N^3$, choose $T=N^3$ and $W=\min(V,T)$. Since $W\ge1$ and
$J^\kk\le T$, the second term in \eqref{eq:long} is absorbed by the first.
Cover $\mathcal R$ by $O(UV/(TW))$ such boxes. This proves the upper
bound by the volume term for all $p$ under consideration, even with
coefficients and translations. For $N^2\le U\le N^3$, take $T=U,W=V$.
Then \eqref{eq:long} proves the assertion with coefficients in
Theorem~\ref{th:main}, using the first row in \eqref{eq:table}.

It remains to work with unit coefficients and $U\le N^3$. On each
layer with $Y\ge N^2$ use \eqref{eq:long} with $T=Y$, $W=\vlay$,
covering the layer by a bounded number of boxes. We apply the local
estimate to the measured part of each box, repeated periodically in
the first two variables. This gives
$$
C_\eps N^{p+\eps}\left(N^{y+\beta-\kk}+\mathcal A\right)
$$
for $p>10$, and only the first term for $p\le10$. The bound with
$g_\sigma=1$ suffices for the entire first row and for $p\ge11$ in
the second row.

Suppose the box is positive, $\rho\ge0$ and $10<p<11$. Write
$d=\kk-2$ and $e_*=11-p=1-2d$. We need
$\mathcal A\lesssim1+N^{y+\beta-\kk}$. If $y\ge\kk$, the crude bound
$\mathcal A\le N^{\beta e_*/4}\le N^\beta$ suffices. Where
\eqref{eq:largeu} fails we have $\vlay\sim Y$. Here the same bound
suffices since $ye_*/4\le2y-\kk$ for $y\ge2$.

On \eqref{eq:largeu} with $2\le y<\kk<5/2$, apply
Lemma~\ref{le:diff} with $l=\sigma$ to all subintervals of a node
of length $\sigma$. This is legitimate after period repetition and
affine normalization since the phases on the measured set agree with
the original ones up to constants. As $J\sim N$, \eqref{eq:amp}
holds with
$$
g_\sigma=C\left(N^{(y-3)/3}+\sigma^{-1}N^{-y/3}\right).
$$
By \eqref{eq:width} with $r=e_*,e_*+d$,
$$
\mathcal A\lesssim N^{E_1(\beta)}+N^{E_2(\beta)},\quad
E_1(b)=be_*/4+(y-3)d/3,\quad E_2(b)=b(e_*+d)/4-yd/3.
$$
The volume term starts to dominate at $b=\kk-y$. Write
$a=y-2$, so $0\le a<d$ and $\kk-y=d-a$. Direct substitution gives
$$
\begin{aligned}
12E_1(\kk-y)&=-d-6d^2+a(10d-3)\le-d(1+2d),\\
12E_2(\kk-y)&=-d(5+3d)-a(3+d)\le-d(5+3d).
\end{aligned}
$$
In the first line use $a\le d$ if $10d-3>0$ and $d<1/2$.

Both functions of $b$ have slopes in $[0,1/4]$. Thus
\begin{equation}\label{eq:slope}
E_i(\beta)\le E_i(\kk-y)+\tfrac14\max(0,y+\beta-\kk)
\le\max(0,y+\beta-\kk).
\end{equation}
This proves the required estimate for $Y\ge N^2$.

\section{Rational arcs and the continuous integral}\label{sec:arcs}

\subsection{Poisson summation}

Fix a layer with $Y<N^2$, or either part of it in the split
at \eqref{eq:largeu}. We use a smooth cutoff $0\le w_N\le1$, equal
to one on $\dom$ and supported at distance less than $1/(4N)$
from that interval. Take it with
$$
\|w_N^{(j)}\|_\infty\lesssim N^j,\quad
\|w_N^{(j)}\|_1\lesssim N^{j-1}\quad (j=1,2).
$$
It has exactly the required values at the grid points $n/N$ since $N$
is an integer. This short transition is important when $\rho$ vanishes at an endpoint.
The extended ratio can then be negative nearby, so applying the positive-box
estimate on the whole extension would change the hypotheses. We estimate
the continuous integral on $\dom$ and bound the transition intervals
separately. We may assume $N$ is large relative to the
fixed extension used in Section~\ref{sec:layers}.

Set $Q=\lfloor N Y^{-1/2}\rfloor$. By Dirichlet approximation and
periodicity, cover the second variable by arcs
$$
X_2=N^2 c/q+B,\quad 1\le q\le Q,\quad
0\le c<q,\quad (c,q)=1,\quad |B|\le R_q=N^2/(qQ).
$$
For each arc let $\lambda=N/q$. We have $Y\le R_q\le\lambda^2$
and $R_q\sim\lambda Y^{1/2}$, with $\lambda\ge Y^{1/2}$. Set
$$
A=X_1,\quad u=X_3,\quad v=X_4,\quad
P(t)=Bt^2+u\phi(t)+v\psi(t).
$$
For a compactly supported $C^2$ cutoff $\eta$ in the enlarged interval,
define
$$
S_\eta=\sum_{n\in\Z}\eta(n/N)e(cn^2/q+An/N+P(n/N)).
$$
Poisson summation in each residue class gives
\begin{equation}\label{eq:poisson}
S_\eta=\lambda\sum_{m\in\Z}G_q(c,m)
\int\eta(t)e((A-m\lambda)t+P(t))\,dt,\quad
G_q(c,m)=\sum_{r\bmod q}e((cr^2+mr)/q).
\end{equation}
The bound $|G_q(c,m)|\le\sqrt{2q}$ follows by squaring, since only
differences $l$ with $2cl\equiv0\bmod q$ survive.

We record the integration by parts estimate of \cite[Lemma 2.2]{FFGH}
in the form used here. Suppose $\eta$ is supported on an interval
$D$ of length $O(\Delta)$ with
\begin{equation}\label{eq:farhyp}
\Delta^j\|\eta^{(j)}\|_\infty\lesssim1\ (0\le j\le2),\quad
\Delta |P''|+\Delta^2 |P'''|\lesssim\lambda\ \text{on }D .
\end{equation}
The terms of \eqref{eq:poisson} for which
$\dist(m\lambda-A,P'(D))\ge\lambda$ have total absolute value at most
$C\sqrt q/(\lambda\Delta)$. Indeed, in the distance range
$[j\lambda,(j+1)\lambda)$ for $j\ge1$, two integrations by parts
after rescaling $D$ give $O(\Delta(j\lambda\Delta)^{-2})$ for
each integral. The second and third derivatives of the rescaled phase
are $O(\lambda\Delta)$. There are $O(1)$ terms per distance range.
There are also only $O(1)$ remaining indices, since $P'(D)$ has length
$O(\lambda)$.

\subsection{A maximal integral on the original interval}

Define
$$
\mathcal I(A,B,u,v)=
\sup_D\left|\int_D e(At+P(t))\,dt\right|,
$$
where $D$ ranges over subintervals of $\dom$.
The supremum is measurable by restriction to a countable dense family.

\begin{lemma}\label{le:cont}
For $1\le V\le U\le N^3$ and $\mathcal R$ as in Theorem~\ref{th:main},
\begin{equation}\label{eq:cont}
\int_{\R^2\times\mathcal R}\mathcal I(A,B,u,v)^p\,dA\,dB\,du\,dv
\lesssim (\log(2N))^2\loss .
\end{equation}
\end{lemma}

\begin{proof}
Write $f(t)=At+P(t)$. For $Z\ge1$, if $\mathcal I>C_3/Z$ with
$C_3$ sufficiently large, then at a point $t$ of a fixed grid of
spacing $1/Z$ in $\dom$, including the endpoints, one has
\begin{equation}\label{eq:jet}
|f'(t)|\lesssim Z,\quad |f''(t)|\lesssim Z^2,\quad
|u+v\rho(t)|\lesssim Z^3,\quad |v|\lesssim Z^4.
\end{equation}
Indeed $P'''=\phi'''(u+v\rho)$ has at most one zero unless $u=v=0$.
Thus $f''$ and $f'$ have at most two and three intervals of
monotonicity respectively, with constant derivatives allowed.
On an interval realizing the strict inequality, first remove the parts
where $|f'|>Z$, splitting into monotonicity intervals. From the rest
remove those where $|f''|>Z^2$, then those where $|u+v\rho|>Z^3$.
Each step uses only boundedly many intervals. The first, second and
third derivative tests for integrals, respectively, give a total
contribution of $O(1/Z)$. If $|v|\ge Z^4$, the remaining set itself
has length $O(1/Z)$ by the lower bound on $|\rho'|$. This would
contradict the choice of $C_3$. Thus \eqref{eq:jet} holds at some
point. Within distance $1/Z$ the Lipschitz bound for $\rho$ gives
$|u+v\rho|\lesssim Z^3$. Integrating twice moves the derivative
bounds to the grid.

For each grid point and fixed $u,v$, the map
$(A,B)\mapsto(f'(t),f''(t))$ has determinant two, giving area $O(Z^3)$.
There are $O(Z)$ points. The volume of the level set in
$\R^2\times\mathcal R$ is therefore at most
\begin{equation}\label{eq:level}
C Z^4\min(U,Z^3)\min(V,Z^4)
\le C\min(Z^{11},VZ^7,UVZ^4).
\end{equation}
For the second row of \eqref{eq:table}, we obtain in addition
$C Z^{10}\log(2Z)$. Indeed, $u,v\ge0$ and $\rho\ge0$. The region
$v\le Z^3$ contributes $O(Z^{10})$. For $Z^3<v\lesssim Z^4$ we must
have $\rho(t)\lesssim Z^3/v$. Monotonicity and the derivative lower bound confine $t$ to an
interval of length $O(Z^3/v)$, even if $\rho$ vanishes at an endpoint.
At spacing $1/Z$ this leaves at most $C(1+Z^4/v)$ grid points. For
each of them the admissible $u$ interval has length $O(Z^3)$.
Including the $(A,B)$ area and integrating gives
$$
C Z^6\int_{Z^3}^{C' Z^4}(1+Z^4/v)\,dv
\lesssim Z^{10}\log(2Z).
$$

Sum these volume bounds times $Z^{-p}$ over dyadic $Z\ge1$.
For the first row the transitions are at $V^{1/4}$ and $U^{1/3}$.
For the second row use $Z^{10}\log(2Z)$ up to $V^{1/3}$ and
\eqref{eq:level} above it. Ignoring logarithms, the largest
contributions in the two cases are respectively
$$
\max(1,V^{(11-p)/4},VU^{(7-p)/3}),\quad
\max(1,V^{(10-p)/3},VU^{(7-p)/3}).
$$
These maxima are precisely the entries of \eqref{eq:table} since
$U\ge V$. The tail above $U^{1/3}$ has exponent $4-p\le-2$.
There are only $O(\log(2N))$ preceding scales, so the estimate is
uniform even as $p$ approaches a transition.
\end{proof}

\subsection{Partition according to curvature}\label{sec:tree}

We now fix $q,c$ and the three parameters $B,u,v$ in their ranges
on the arc and the chosen part of the layer. Set $F=P''$ in this
subsection and take dyadic $D$ with
$$
D\le1+|B|+|u|+|v|<2D,\quad D\lesssim R_q\le\lambda^2.
$$
We have $|F|+|F'|+|F''|\lesssim D$.
When $D$ is large the reverse lower bound holds as well, by
\eqref{eq:class} applied to the linear map from $(B,u,v)$ to
$(P'',P''',P^{(4)})$.

Use the cubic spline $b_4=\one_{[0,1]}^{*4}$. Its integer translates
sum to one, and it satisfies
$$
b_4(t)=2^{-3}\sum_{l=0}^4\binom4l b_4(2t-l).
$$
Both facts follow by convolution from the tiling by unit intervals
and subdivision into halves. In particular, the sums of the even and odd
refinement coefficients are respectively $(1+6+1)/8$ and $(4+4)/8$.
Start with translates of this spline
at a fixed small dyadic step $\tau_0$, multiplied by $w_N$.
The step is small enough that a fixed enlargement of each initial
spline meeting the support of $w_N$ lies inside the extended interval.
At step $\tau$ a spline centered at $t_0$ has support of length
$4\tau$. Retain or subdivide it by the rule below, merging children
with identical centers before the next step. The sum of refinement
coefficients of each parity is one, so all coefficients after merging
belong to $[0,1]$.

Set $S=|F(t_0)|$, $V_0=|F'(t_0)|+D\tau$. Take a sufficiently large fixed
$C_4$.
\begin{enumerate}
\renewcommand{\labelenumi}{(\roman{enumi})}
\item If $\tau(S+V_0\tau)\le\lambda$, retain the spline as a core piece.
\item Otherwise, if $S\ge C_4 V_0\tau$, retain it as a regular piece.
\item In all other cases subdivide it.
\end{enumerate}
This procedure is independent of $A$. Each retained summand is a scalar
of modulus at most one times a fixed cutoff
$\eta(t)=w_N(t)b_4((t-t_0)/\tau+2)$.
Only the scalar and the decision to retain it depend on the three
parameters.

\begin{lemma}\label{le:sites}
Every retained step satisfies $\tau\gtrsim1/\lambda$. For each fixed
$(B,u,v)$ the total number of retained pieces is $O(\log^2(2N))$.
On a fixed enlargement of each regular support,
\begin{equation}\label{eq:regular}
|P''|\sim S,\quad |P'''|\lesssim S/\tau,\quad
D\tau^2\lesssim S\lesssim D\tau,\quad S\tau\gtrsim\lambda .
\end{equation}
\end{lemma}

\begin{proof}
At each child the value of $V_0$ is comparable to that at its parent,
since $|F''|\lesssim D$. The parent failed both stopping tests.
Its size bound implies $\lambda\lesssim D\tau$ and hence
$\tau\gtrsim1/\lambda$. Also, at every visited center,
\begin{equation}\label{eq:site}
S\lesssim\tau V_0.
\end{equation}
Indeed this holds at the parent by failure of the regularity test and
is preserved in moving to the child by Taylor's formula. At the
initial step it holds by increasing the constant depending on $\tau_0$.
The core test necessarily succeeds once the step is sufficiently
small. Thus there are $O(\log(2N))$ levels. For regular pieces use the
test $S\ge C_4 V_0\tau$ and Taylor's formula on the enlarged support.
The remaining assertions of \eqref{eq:regular} follow from
\eqref{eq:site} and failure of the core test.

It remains to count the centers at each level. Bounded $D$ or a
step bounded below by a fixed constant gives only a bounded number.
When $|F'(t_0)|\ge C_5D\tau$ group these derivatives in dyadic ranges
of size $V_1$. There are $O(\log(2N))$ ranges. On an interval of
length $c\tau$ about each center in one range we have
$|F'|\sim V_1$ and $|F|\lesssim\tau V_1$, by \eqref{eq:site}.
Choose $c$ small enough that these intervals are disjoint.
Their total length is $O(\tau)$ by change of variables on the
at most two intervals of monotonicity of $F$.

In the other case $|F'|\lesssim D\tau$ and $|F|\lesssim D\tau^2$
at the centers. Thus $|u|+|v|\gtrsim D$ from
$F=2B+u\phi''+v\psi''$. Since $|u+v\rho|\lesssim D\tau$ there,
we have $|v|\gtrsim D$ for sufficiently small $\tau$.
The lower bound for $|\rho'|$ places all these centers in an interval
of length $O(\tau)$. This completes the count.
\end{proof}

\subsection{The core pieces}

On a core support Taylor's formula gives
$|P''|\lesssim\lambda/\tau,\ |P'''|\lesssim\lambda/\tau^2$.
Since $\tau\gtrsim1/\lambda\ge1/N$, the cutoff satisfies
$$
\|\eta\|_1\lesssim\tau,\quad
\|\eta'\|_1\lesssim1,\quad
\|\eta''\|_1\lesssim N .
$$
The transition in $w_N$ requires a modification of \eqref{eq:farhyp}.
In the distance range $[j\lambda,(j+1)\lambda)$ for $j\ge1$,
write $\delta=j\lambda$. One integration by parts gives $O(1/\delta)$.
Two integrations by parts bound each integral in \eqref{eq:poisson} by
a constant times
$$
\frac{\|\eta''\|_1}{\delta^2}
+\frac{\|\eta'\|_1\|P''\|_\infty+\|\eta\|_1\|P'''\|_\infty}{\delta^3}
+\frac{\|\eta\|_1\|P''\|_\infty^2}{\delta^4}
\lesssim\frac{N}{\delta^2},
$$
where the suprema are on the support interval. There are $O(1)$
terms per range. The bounds agree when $j=q=N/\lambda$. Including the factor
$\lambda\sqrt{2q}$ in \eqref{eq:poisson}, the far terms cost at most
$$
C\lambda\sqrt q\left(\sum_{j\le q}\frac1{j\lambda}+
\sum_{j>q}\frac{N}{j^2\lambda^2}\right)
\lesssim\sqrt q\log(2q).
$$

There are $O(1)$ near terms since the variation of $P'$ is $O(\lambda)$.
For each such $m$ the part outside $\dom$ has length $O(1/N)$
and costs $O(q^{-1/2})$ including the prefactor. On the original interval
the integral is bounded by $C\mathcal I(A-m\lambda,B,u,v)$ by the bounded
variation of the weight. Thus by Lemma~\ref{le:sites}, up to powers
of $\log(2N)$, the $p$th power of the total core contribution is bounded by
$$
N^{p/2}+N^p q^{-p/2}\sum_{m\in\Z}
\mathcal I(A-m\lambda,B,u,v)^p.
$$
The sum was enlarged only after bounding the pointwise number of terms.

For the first term sum the box volumes, using
$\sum_{q\le Q}qR_q\lesssim N^2$.
For the second term the integral of the sum in $A$ over $[0,N]$
is exactly $q\int_{\R}\mathcal I(A,B,u,v)^p\,dA$, since $N=q\lambda$.
There are at most $q$ possible numerators for each denominator.
Lemma~\ref{le:cont} therefore bounds the contribution, after summation
over all arcs, by
$$
C_\eps N^\eps\left(N^{p/2+3}Y\vlay+
N^p\loss\sum_{q\le Q}q^{2-p/2}\right)
\lesssim_\eps N^{p+2\eps}\left(N^{y+\beta-\kk}+\loss\right).
$$
Indeed the area of the layer is $O(Y\vlay)$, and the denominator sum
is $O(\log(2N))$ even at $p=6$. We can take a smaller initial exponent.

\section{Regular pieces and completion of the proof}\label{sec:apply}

\subsection{A short sum bound}

On each regular piece replace $S$ by a dyadic number within a factor
two of it. Define
\begin{equation}\label{eq:regularpar}
L=S\tau^2,\quad J_0=S\tau/\lambda,\quad
\Delta=\lambda/S,\quad M=N/\sqrt{qS}.
\end{equation}
Then $J_0\gtrsim1$, $J_0^2\lesssim L$, $S\lesssim\lambda^2$ and
$M^2J_0=N\tau$.

We use a version of the short sum estimate in
\cite[Lemma 3.2]{FFGH}. Suppose $\widetilde P$ is a real phase on
a subinterval and its small margin of total length $O(\Delta)$, with
$$
|\widetilde P''|\sim S,\quad
|\widetilde P'''|\lesssim S/\Delta .
$$
Then for every $A'$ the sum
\begin{equation}\label{eq:short}
\sum_{n/N\text{ in the subinterval}}
\eta(n/N)e(cn^2/q+A'n/N+\widetilde P(n/N))
\end{equation}
is $O(M\log(2N))$ in modulus, if the margin has length comparable
to $\Delta$ on both sides. We require the derivative bounds on the
entire interval including both margins. One may intersect the initial
subinterval with the spline support before adding the margins.

First omit $w_N$ from $\eta$. Insert a smooth cutoff equal to one
on the subinterval and supported on the enlarged interval, with
derivatives of order $j$ bounded by $C_j\Delta^{-j}$. Its product
with the spline satisfies the same derivative bounds since
$\Delta\lesssim\tau$. Applying \eqref{eq:farhyp} with $\widetilde P$,
the far terms in \eqref{eq:poisson} cost
$$
O(\sqrt q/(\lambda\Delta))=O(\sqrt q S/\lambda^2)=O(M),
$$
since $S^{3/2}\lesssim\lambda^3$. The remaining $O(1)$ integrals
are $O(S^{-1/2})$ each by the second derivative test with bounded
variation amplitude. Multiplying by $\lambda\sqrt{2q}$ gives $O(M)$.
Convolution in the first variable with the Dirichlet kernel gives
\eqref{eq:short} with the asserted logarithm.
Finally restore $w_N$ by summation by parts using its bounded total variation.

\subsection{Rescaling and the short sum hypothesis}

Fix the step $\tau$, center $t_0$, dyadic sizes $D,S$, and $q,c$.
Let $\mathcal V$ consist of those triples $(B,u,v)$ for which the
piece is retained as regular with these sizes. We can assume the set
is nonempty. Drop its bounded scalar coefficient in estimating the
integral. Apply \eqref{eq:rescale} with $t=t_0+\tau r$.
Initially $-2\le r\le2$. Denote the new physical coordinates by $Z$.
The dual change of variables gives
\begin{equation}\label{eq:regmap}
Z_1=\tau(A+P'(t_0)),\quad Z_2=\tau^2P''(t_0)/2,\quad
Z_3=\tau^3(u+\rho(t_0)v),\quad Z_4=\tau^4 v .
\end{equation}
The determinant is $\tau^{10}$. In the new variables the sum, apart
from a factor of modulus one, is
$$
\sum_{n}\eta(n/N)e(cn^2/q)
e(Z\cdot\gam_{I_0}(r_n)),\quad r_n=(n/N-t_0)/\tau .
$$
We use $I_0$ to label the normalization centered at $t_0$ and of scale
$\tau$. The last three coordinates of the image of $\mathcal V$ lie
in intervals of lengths
\begin{equation}\label{eq:regshape}
O(L),\quad O(L),\quad O(W),\quad
W=\tau^4\min(\vlay,D)\lesssim L .
\end{equation}
Indeed, $|u+\rho(t_0)v|\lesssim S/\tau$ and $D\tau^2\lesssim S$
by \eqref{eq:regular}.

We apply Proposition~\ref{pr:local} with $T=C_6 L$, $J$ dyadic
comparable to $J_0$, and $\Lambda=C_7 M\log(2N)$, choosing the
constants so that $J^2\le T$ and $1\le T$. The bounded parameter
range in $r$ can be split into four intervals of unit length and
translated. Translating the parameter preserves the form of the
first two coordinates after a shear in the first physical coordinate,
which has no effect on the short sum bounds.
Indeed, writing $r=r_0+s$ replaces $Z_1$ by $Z_1+2r_0Z_2$.
When $Z_1$ ranges over an interval of length $L$ this new coordinate
has range $O(L)$ since $|r_0|\le2$ and the range of $Z_2$ is $O(L)$.

We verify \eqref{eq:hyp}. Fix an actual point of the image and a
parameter subinterval of length $\sigma$ in the normalized variable.
Its short intervals have length at most $1/(J\sigma)$ after the
additional rescaling, hence length $O(\tau/J)=O(\Delta)$ in $t$.
The quadratic rational phase is part of the coefficients and remains
unchanged. A variation of size $c_0 T_I$ in the new physical coordinates
adds to the real phase a linear combination of the normalized
coordinates with coefficients $O(c_0T_I)$. Here
$$
T_I=T\sigma^2=C_6L\sigma^2.
$$
The normalized curve has bounded derivatives on a fixed small
enlargement of the new interval. This follows by the same Taylor
argument as in Section~\ref{sec:geometry}, using the extension at
the ends where necessary.

Returning to $t$, the changes in the second and third derivatives
are bounded by
$$
C c_0 T_I/(\tau\sigma)^2\lesssim c_0 S,\quad
C c_0 T_I/(\tau\sigma)^3\lesssim c_0 S/(\tau\sigma).
$$
As $J\sigma\ge1$ and $\Delta\lesssim\tau\sigma$, the second
derivative stays comparable to $S$ for small fixed $c_0$ and the
third is $O(S/\Delta)$. These bounds hold also on margins of
length a sufficiently small fixed multiple of $\Delta$. If necessary,
split the short interval into a bounded number of shorter intervals
when inserting the smooth cutoff in \eqref{eq:short}. This verifies
\eqref{eq:hyp} with the stated $\Lambda$ for every node, including
those whose expanded boxes extend outside the original arc.
All parameters and the inverse of $\Lambda$ have at most polynomial
growth in $N$.

\subsection{Period averaging and amplitude control}

The modulus in the $Z$ variables is periodic in $Z_1$ with period
$N\tau$, since $N\tau r_n=n-Nt_0$. Thus the range in $Z_1$
obtained from $0\le A\le N$ in
\eqref{eq:regmap} can be replaced by $[0,N\tau]$ for each fixed
triple of the last variables. First integrate over the image of
$\mathcal V$ in those variables. If $g(Z_1)$ denotes the resulting
nonnegative periodic function for the $p$th power, then
$$
\int_0^{N\tau}g(x)\,dx
\le\frac{N\tau}{L}\sup_s\int_s^{s+L}g(x)\,dx .
$$
Indeed, by Fubini and periodicity,
$$
\int_0^{N\tau}\int_s^{s+L}g(x)\,dx\,ds
=\int_0^L\int_0^{N\tau}g(s+u)\,ds\,du
=L\int_0^{N\tau}g(s)\,ds .
$$
We take the supremum after integrating in the last three variables.
Thus its starting point is common to all triples, including when
$L>N\tau$. Proposition~\ref{pr:local} applies to this interval times
the image of $\mathcal V$, by \eqref{eq:regshape} and the short sum
verification, which did not use a restriction on the first coordinate.

We also record the amplitude information for this application.
For $10\le p\le11$ on \eqref{eq:largeu}, take $l=\tau\sigma$ in
Lemma~\ref{le:diff}. We have $J\lesssim N\tau$ since
$S\lesssim\lambda^2$, so $N\tau\sigma\gtrsim1$. Each subinterval
of a node corresponds to a subinterval of length $O(\tau\sigma)$
in the original parameter. The weight has uniformly bounded supremum
and total variation. At the points of the measured image the phase
in the sum agrees with the original phase up to a constant,
and the averaging above can change only the linear coefficient.
Here $cn^2/q$ is included in the quadratic phase before differencing.
It has no effect on the second derivative of the differenced phase.
Since $\Lambda J\sigma\gtrsim N\tau\sigma/M$, \eqref{eq:diff}
gives \eqref{eq:amp} with
\begin{equation}\label{eq:g}
g_\sigma=C M^2\left(N^{(y-3)/3}
+(\tau\sigma)^{-1}N^{-y/3}\right).
\end{equation}
Here $y$ is the exponent in \eqref{eq:layer}.
We use the third derivative lower bound only at the measured points.
The proof of \eqref{eq:hyp} on the larger neighborhoods used a second
derivative lower bound.

\subsection{Summation over the arcs}

There are $O(1/\tau)$ possible centers for a fixed step.
Lemma~\ref{le:sites} bounds the pointwise number of active pieces by
a power of $\log(2N)$, so we may sum their $p$th moments with a
logarithmic loss. For a fixed arc and dyadic parameters $D,S,\tau$,
the common factor in \eqref{eq:local} and \eqref{eq:local10}, including
the centers, period averaging and the Jacobian, is at most
$C_\eps N^\eps$ times
\begin{equation}\label{eq:common}
\tau^{-1}\frac{N\tau}{L}\tau^{-10} M^p J_0^{p/2}L^3
=N^{1+p/2}\tau^{p/2-6}S^2
\lesssim N^{1+p/2}\tau^{p/2-4} D^2.
\end{equation}
Here we used $M^2J_0=N\tau$ and $S\lesssim D\tau$.
If parameters of the local estimate vary with the center, we may
use common upper bounds for their contributions.

Multiply \eqref{eq:common} first by $W\le\tau^4\vlay$. The remaining
power of $\tau$ is $p/2>0$. Since $D\lesssim R_q$ and
\begin{equation}\label{eq:sumq}
\sum_{q\le Q}qR_q^2=\frac{N^4}{Q^2}\sum_{q\le Q}\frac1q
\lesssim N^2Y\log(2N),
\end{equation}
summing over arcs and the logarithmically many dyadic choices costs
at most $C_\eps N^{3+p/2+\eps}Y\vlay=
C_\eps N^{p+\eps}N^{y+\beta-\kk}$.
This completes the regular pieces for $6\le p\le10$.

Suppose now that $10<p\le12$ and set $d=\kk-2$.
For the second term of \eqref{eq:local}, let
$x=S/R_q\lesssim1$ and $z=2-y>0$. Using
$R_q\sim\lambda Y^{1/2}$ and $\lambda\ge Y^{1/2}$, we have
\begin{equation}\label{eq:extra}
\begin{aligned}
M^2&=N\lambda/S\lesssim x^{-1}N^{z/2},\\
J^\kk/T&\lesssim S^{\kk-1}\tau^{\kk-2}\lambda^{-\kk}
\lesssim x^{\kk-1}\tau^d Y^{d/2}.
\end{aligned}
\end{equation}
The power $p/2-4$ in \eqref{eq:common} is positive here.
By \eqref{eq:sumq} the extra term divided by $N^{p+\eps}$ is thus
bounded by a constant times the supremum over the remaining parameters of
\begin{equation}\label{eq:price}
N^{-\kk z/2} x^{\kk-1}\tau^d
\sup_\sigma \sigma^{2\kk-5}\min(1,\vlay\sigma^4)g_\sigma^d .
\end{equation}
To check the exponent, the sum of $qR_q^2$ gives $N^2Y$ up to a
logarithm. Combining this with \eqref{eq:common} and \eqref{eq:extra}
and dividing by $N^p$ leaves
$$
N^{1+p/2+2-p}Y^{1+d/2}
=N^{-\kk}Y^{\kk/2}=N^{-\kk z/2}.
$$
We have used $W\le\vlay$
and absorbed all logarithms by decreasing earlier exponents.
For $11\le p\le12$ use $g_\sigma=1$ and $2\kk-5\ge0$. For
$10<p<11$ the choice $g_\sigma=1$ gives at most
$C N^{-\kk z/2}\vlay^{(11-p)/4}$, sufficient for the first row of
\eqref{eq:table}.

It remains to consider the second row for $10<p<11$. Again
$e_*=11-p=1-2d$. Where \eqref{eq:largeu} fails we have $\vlay\sim Y$
and the preceding estimate suffices, since
$$
-\kk(2-y)/2+ye_*/4=5y/4-\kk\le2y-\kk .
$$
On \eqref{eq:largeu} use \eqref{eq:g} and \eqref{eq:extra}.
The factor $x^{-d}$ is absorbed by $x^{\kk-1}$ and $\tau^{-d}$
by $\tau^d$. By \eqref{eq:width} with $r=e_*,e_*+d$ and the identities
$$
z/2+(y-3)/3=-y/6,\quad z/2-y/3=1-5y/6,
$$
the expression in \eqref{eq:price} is bounded by a constant times
$N^{E_3(\beta)}+N^{E_4(\beta)}$, where
$$
\begin{aligned}
E_3(b)&=-\kk z/2+be_*/4-yd/6,\\
E_4(b)&=-\kk z/2+b(e_*+d)/4+(1-5y/6)d .
\end{aligned}
$$
At $b=\kk-y=d+z$, substituting $y=2-z$ gives
$$
\begin{aligned}
12E_3(\kk-y)&=-d(1+6d)-z(9+10d),\\
12E_4(\kk-y)&=-d(5+3d)-z(9-d).
\end{aligned}
$$
These are nonpositive. The two slopes in $b$ again belong to $[0,1/4]$,
so the comparison \eqref{eq:slope} holds for $i=3,4$ as well.
Together the regular and core pieces cost
$$
O_\eps\left(N^{p+\eps}(\loss+N^{y+\beta-\kk})\right)
$$
per layer. Summing over the $O(\log(2N))$ layers with a smaller initial
exponent and using $Y\vlay\le UV$ proves Theorem~\ref{th:main}.

\section{Moments and integer tuples in the first spacing problem}\label{sec:spacing}

\subsection{Widths smaller than one}

We first compare averages over short intervals in either of the last
two variables with averages over unit intervals. Suppose that
$|u-u'|,|v-v'|\le2$. Take a fixed smooth function $\chi$ which is
one on $\dom$ and supported in the extended interval of
Section~\ref{sec:layers}. The multiplier
$$
m(t)=\chi(t)e((u-u')\phi(t)+(v-v')\psi(t))
$$
satisfies $\|m\|_1+\|m''\|_1\lesssim1$, so $\|\widehat m\|_1\lesssim1$.
Fourier inversion gives
$$
S_I(X_1,X_2,u,v)=
\int_\R\widehat m(\xi) S_I(X_1+\xi,X_2,u',v')\,d\xi.
$$
By Minkowski's inequality and the full period in $X_1$, the $L^p$ norm
in that variable is bounded by a constant times the norm at $u',v'$.
Interchanging the pairs gives the reverse bound. Apply the comparison
only in coordinates of width less than one, keeping the others fixed.
For $\widetilde U=\max(1,U)$ and $\widetilde V=\max(1,V)$ let
$\widetilde\Omega$ be the resulting enlarged box. Averaging gives
\begin{equation}\label{eq:small}
\frac{\meas_p(I,\Omega)}{UV}
\sim\frac{\meas_p(I,\widetilde\Omega)}{\widetilde U\widetilde V}.
\end{equation}
The same comparison allows one to replace evaluation at $v=0$ by an
average over $0\le v'\le1$.

\subsection{Power functions in the spacing problem}

For $\phi(t)=t^{3/2}$ and $\psi(t)=t^{1/2}$ we have
$$
\phi'''(t)=-\tfrac38t^{-3/2},\quad
\psi'''(t)=\tfrac38t^{-5/2},\quad \rho(t)=-1/t,\quad \rho'(t)=1/t^2.
$$
The hypotheses \eqref{eq:class} hold on both choices of $\dom$.
After exchanging the functions the ratio becomes $-t$. Thus either
ordering gives the first row of \eqref{eq:table}, also on positive boxes.

In \eqref{eq:spacing} change variables by
$X_1=Nx_0$, $X_2=N^2x_1$, $u=x_2/\delta$, $v=x_3/\Delta$.
This gives the positive-box integral divided by $N^3 UV$, with
$U=1/\delta$ and $V=1/\Delta$. Exchange the last two variables and
the functions if $U<V$. After \eqref{eq:small} the ordered widths are
$1/r$ and $1/s$. With these widths the normalized expression on the
right of \eqref{eq:main}, apart from $N^\eps$, becomes
$$
N^{p/2}+N^{p-3}rs\loss,\quad
\loss=\begin{cases}
s^{-3/4}&p=8,\\
s^{-1/4}&p=10,\\
1&p=12.
\end{cases}
$$
This proves \eqref{eq:spacemain}. Setting $v=0$ and applying the
unit-interval comparison with $p=8$ gives \eqref{eq:eighth}.

\subsection{Sharp tolerances}

For $p=2m$ and a function $f$ of the integer index let
$$
Df=\sum_{j=1}^m f(n_j)-\sum_{j=m+1}^{2m} f(n_j).
$$
In particular $Dn$ and $Dn^2$ refer to $f(n)=n$ and $f(n)=n^2$.
Let $\mathcal C_p(\delta,\Delta)$ count the ordered tuples in
$(I_*\cap\Z)^p$ satisfying
\begin{equation}\label{eq:tuple}
Dn=Dn^2=0,\quad |D(t_n^{3/2})|\le\delta,\quad
|D(t_n^{1/2})|\le\Delta .
\end{equation}
Here use the original $U=1/\delta$, $V=1/\Delta$ without reordering
or enlarging the widths. Write $G(u,v)$ for the integral of
$|S_{I_*}|^p$ over the first two periods divided by $N^3$.
Orthogonality gives
$$
G(u,v)=\sum_{Dn=Dn^2=0} e(u\xi+v\zeta),\quad
\xi=D(t_n^{3/2}),\quad \zeta=D(t_n^{1/2}).
$$
We show that
\begin{equation}\label{eq:compare}
\mathcal C_p(\delta,\Delta)\sim
\frac1{UV}\int_{-U}^U\int_{-V}^V G(u,v)\,dv\,du .
\end{equation}

Set $w(x)=\max(1-|x|,0)$ and
$k(x)=\sin(\pi x)/(\pi x)$, with $k(0)=1$.
Insert $w(2u/U)w(2v/V)$ in the integral in \eqref{eq:compare}.
Since $\widehat w=k^2$, each tuple receives the weight
$$
\tfrac14 k(U\xi/2)^2 k(V\zeta/2)^2.
$$
This is nonnegative everywhere and bounded below by a positive
constant on the tuples in \eqref{eq:tuple}. As $G\ge0$, this proves
one inequality. Conversely $k(x/2)^2$ is bounded below on $[-1,1]$
and has Fourier transform $2w(2\xi)$. Majorize the integral in
\eqref{eq:compare} by a constant times the integral on $\R^2$ with
weight $k(u/(2U))^2k(v/(2V))^2$. The weight is integrable, so we can integrate the finite sum
term by term. After division by $UV$ the resulting weight is
$4w(2U\xi)w(2V\zeta)$, at most four and supported within the
tolerances in \eqref{eq:tuple}. Since $k(x)\ge2/\pi$ for
$|x|\le1/2$, the two comparisons give the explicit bounds
$$
\frac4{\pi^4}\mathcal C_p(\delta,\Delta)
\le \frac1{UV}\int_{-U}^{U}\int_{-V}^{V}G(u,v)\,dv\,du
\le \frac{\pi^4}{4}\mathcal C_p(\delta,\Delta).
$$
The comparison is made on the symmetric rectangle. On a positive
rectangle individual terms in the expansion of $G$ need not have
nonnegative integrals. The symmetric box has the same row
of \eqref{eq:table} as the positive box for these phases. Applying
\eqref{eq:small} and Theorem~\ref{th:main} to the right side of
\eqref{eq:compare} completes the proof of Theorem~\ref{th:spacing}.

\par\medskip
\Needspace{10\baselineskip}
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}